\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Gaussian limits for deterministic waves on every lattice circle},pdfauthor={Mark Gladden}}
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[proposition]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathcal N}
\newcommand{\Law}{\mathcal L}
\newcommand{\dtv}{d_{\mathrm{TV}}}
\newcommand{\cns}{c_{\mathrm{NS}}}
\newcommand{\tr}{\mathsf T}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\U}{\mathcal U}
\newcommand{\W}{\mathcal W}
\newcommand{\X}{\mathcal X}
\definecolor{deep}{HTML}{194260}
\definecolor{sea}{HTML}{14736F}
\definecolor{pale}{HTML}{DDEFEA}
\definecolor{amber}{HTML}{AA5314}
\definecolor{sand}{HTML}{FCEDD8}
\title{Gaussian limits for deterministic waves\\on every lattice circle}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study real deterministic eigenfunctions of unit mean square on the square two-torus. At a uniform point their values converge in law to a standard Gaussian if and only if the largest Fourier amplitude tends to zero. Necessity is elementary. For sufficiency we assume the uniform $L^p$ bounds of Lin Zhang and Wei Zhang for finite $p$ and the empty-boundary case of the height inequality in the OpenAI preprint. Under the vanishing amplitude condition, the total absolute weight of zero sums without a complete pairing tends to zero at every fixed order, even on sparse supports. The key step extracts a second homogeneous equation by controlling the primes of all summand ratios simultaneously. We deduce total variation convergence of the values for every fixed absolutely continuous sampling law and spatial asymptotics for nodal domains of either sign. If the angular measures converge, we also obtain smooth local Gaussian limits. The normalized gradients then converge in total variation to their Gaussian limit exactly when the limiting directions span the plane.
\end{abstract}

\section{The Gaussian criterion}\label{sec:start}
Write \(\T^2=\R^2/\Z^2\), with Haar probability \(du\), and \(e(t)=\exp(2\pi i t)\). Consider any sequence of nonempty lattice circles and real eigenfunctions
\begin{equation}\label{eq:setup}
 P_n=\{x\in\Z^2:|x|^2=n\},\quad
 f_n(u)=\sum_{x\in P_n}a_x e(x\cdot u),\qquad
 a_{-x}=\overline{a_x},\qquad \sum_{x\in P_n}|a_x|^2=1,
\end{equation}
where \(n\) is a positive integer. Thus \(-\Delta f_n=4\pi^2 n f_n\). The coefficients are deterministic. Put
\[
 \delta_n=\max_x|a_x|,\qquad
 \mu_n=\sum_x |a_x|^2\delta_{x/\sqrt n},\qquad V_n=\frac{\nabla f_n}{2\pi\sqrt n}.
\]
We call the coefficients diffuse if \(\delta_n\to0\). This forces \(n\to\infty\), but permits the number of occupied frequencies to grow more slowly than every positive power of \(|P_n|\). Write \(\dtv(P,Q)=\sup_B|P(B)-Q(B)|\) over Borel sets.

\paragraph{Arithmetic assumptions.}
For the sufficiency results throughout the paper we assume two inputs, in the forms stated in \cite[Theorems A and V0]{ZZ}. The first is the bound of Lin Zhang and Wei Zhang
\begin{equation}\label{eq:ZZ}
 \left\|\sum_{x\in P_n} b_x e(x\cdot u)\right\|_{L^p(du)}
 \le C_p\norm{b}_{\ell^2(P_n)}
 \qquad(1\le p<\infty,\ b\in\C^{P_n}),
\end{equation}
uniformly in \(n\). The second is the empty-boundary specialization of OpenAI's preprint \cite[Theorem A]{OAI}, stated precisely in Section~\ref{sec:cover}. It underlies the written proof of \eqref{eq:ZZ} and will also be used in a modification of the covering argument of \cite[Sections 6--8]{ZZ}. The converse below is elementary.

\begin{main}[Values]\label{thm:values}
For uniform \(U\) on \(\T^2\), the following three conditions are equivalent.
\begin{enumerate}
\item \(\delta_n\to0\).
\item \(f_n(U)\) converges in law to \(\N(0,1)\).
\item \(\dtv(\Law(f_n(U)),\N(0,1))\to0\).
\end{enumerate}
Under the first condition, total variation convergence holds for \(U\) with any fixed probability density \(\rho\in L^1(du)\). If also \(\rho\in L^2(du)\), every moment converges to the corresponding Gaussian moment.
\end{main}

For an even probability measure \(\mu\) on \(S^1\), let \(G_\mu\) be the real centered stationary Gaussian field on \(\R^2\) with covariance
\begin{equation}\label{eq:cov}
 \E G_\mu(y)G_\mu(z)=\int e(\theta\cdot(y-z))\,d\mu(\theta),
 \qquad Q_\mu=\int\theta\theta^\tr\,d\mu(\theta).
\end{equation}

\begin{main}[Local waves and gradients]\label{thm:field}
Suppose \(\delta_n\to0\) and \(\mu_n\Rightarrow\mu\). For \(U\) with any fixed probability density in \(L^1(du)\), the fields
\[
 g_{n,U}(y)=f_n(U+y/\sqrt n)
\]
converge in distribution to \(G_\mu\) in \(C^s\) on every closed square for each integer \(s\ge0\). In particular \(V_n(U)\Rightarrow\N(0,Q_\mu)\), and
\begin{equation}\label{eq:dich}
 \dtv\big(\Law(V_n(U)),\N(0,Q_\mu)\big)
 \longrightarrow
 \begin{cases}
 0&\text{if the support of \(\mu\) spans \(\R^2\)},\\
 1&\text{otherwise}.
 \end{cases}
\end{equation}
In the second case the distance is eventually one.
\end{main}

Use the Nazarov--Sodin constant \(\cns(\mu)\) in the normalization of Kurlberg and Wigman \cite[Proposition 1.1 and (3.3)]{KW}. It is the limiting expected number per unit area of entire nodal loops of \(G_\mu\) in a growing square. A nodal domain of \(f_n\) is a connected component of \(\{f_n\ne0\}\). Give each domain \(D\) a point \(p_D\in D\).

\begin{main}[Nodal domains]\label{thm:nodal}
Suppose \(\delta_n\to0\). For every fixed continuous real \(h\) on \(\T^2\),
\begin{equation}\label{eq:marks}
 \frac1n\sum_D h(p_D)=\cns(\mu_n)\int h\,du+o(1),
\end{equation}
uniformly in the choices of points. For the domains of either sign separately the main term is halved. If \(B\) is a fixed Borel set with area-zero boundary, the number of domains meeting \(B\) and the number contained in \(B\) are each \(n|B|\cns(\mu_n)+o(n)\), again with half the main term for a single sign.
\end{main}

An even measure supported on one antipodal pair gives a random sinusoid and \(\cns=0\), so an additive error matters. No convergence of the angular measures is needed in Theorems~\ref{thm:values} and~\ref{thm:nodal}. The sampling laws and test sets are fixed. We obtain no rate, uniform shrinking-window estimate or nodal length asymptotic.

\subsection{Earlier results and the issue of sparse support}
Bourgain \cite[Definition 1, Lemmas 2 and 5, Remark 1]{Bou} related Gaussian approximation to counts of minimal additive relations and pointed to subexponential bounds for unit equations. His Theorem~4 already gives the global isotropic nodal asymptotic for products of a fixed number of split prime powers under angular equidistribution. Buckley and Wigman \cite[Definitions 1.1--1.2, Theorems 1.3 and 1.6]{BW} obtained the moving constant in \eqref{eq:marks} for the total count. They require bounds for minimally vanishing subsets of distinct frequencies and \(\delta_n^2\le |P_n|^{-1+o(1)}\).

Ingremeau \cite[Hypothesis 1 and Theorem 2]{I} used such conditions for the isotropic local limit on fixed positive-area Borel sets and discussed the role of flatness and anisotropy. In the isotropic case Theorem~\ref{thm:field} dispenses with conditions 4 and 6 there. Indeed, any nonatomic angular limit forces \(\delta_n\to0\). Otherwise a subsequence of atoms of uniformly positive mass would have convergent locations, forcing positive limiting mass in every closed neighborhood of their limit. Sartori obtains nodal counts and a \(C^1\) Gaussian comparison \cite[Theorem 1.1 and Proposition 4.5]{SaD}, and a \(C^2\) local limit along angularly convergent sequences \cite[Lemma 3.2]{SaL}. These results apply even in shrinking balls of radii above \(n^{-1/2+\varepsilon}\) under flatness and density-one restrictions.

For a full circle the threefold additive energy bound of Xie and Zhang \cite[Theorems 1.1--1.2]{XZ} has order \(|P_n|^3\), and they obtain a weak sixth-norm bound for general coefficients. See also \cite[(1.14)--(1.15)]{XZ} for earlier density-one asymptotics. The uniform bounds \eqref{eq:ZZ} control every fixed moment. Our question concerns the limiting constants, including when the support and weights are very uneven. Under the stronger height input used by Goel \cite[Theorems 1.1 and 2.1]{Goel}, his unit-equation bound already suffices whenever \(\delta_n\le |P_n|^{-c}\) for any fixed \(c>0\). We explain this range and give a family far outside it in Section~\ref{sec:rank}.

\subsection{Proof strategy}
A moment of even order \(m\) is a sum over \(x_1+\cdots+x_m=0\). We will prove that tuples without a complete pairing into opposites have negligible \emph{absolute} weight. It suffices to treat minimal zero sums. If these retain positive weight, we show that on a subfamily of positive weight there is an equation
\begin{equation}\label{eq:second}
 c_1x_1+\cdots+c_mx_m=0,\qquad c_i\in\Qb\ \text{not all equal},
\end{equation}
where frequencies are viewed as Gaussian integers. Section~\ref{sec:eliminate} uses this assertion first, eliminating the smallest coefficient class and reducing to lower orders by H\"older's inequality.

The delicate point is to produce \eqref{eq:second}. In \cite[Theorem B, (1.3)--(1.6)]{ZZ} the value of a linear form in \(x_3,\ldots,x_m\) belongs to a bounded-size set depending on \((x_1,x_2)\). Even a single allowed value for each pair need not depend linearly on the pair. In Section~\ref{sec:mass} the completed estimate \eqref{eq:ZZ} lets us compare \emph{any} two summands with independent samples. This gives one height scale and control of the exceptional primes of ratios among \emph{all} summands at once. Section~\ref{sec:cover} then uses the logarithmic derivatives of Zhang and Zhang on all the ratios. The zero sum itself splits into multiplicative classes, giving \eqref{eq:second} by linear algebra. Sections~\ref{sec:weak}--\ref{sec:domains} pass from the resulting moment estimates to the three theorems.

\section{An extra equation and the moment induction}\label{sec:eliminate}
Suppress \(n\) and write \(b_x=|a_x|\), \(\delta=\max b_x\), \(\nu(x)=b_x^2\). Put
\[
 F(u)=\sum_{x\in P_n}b_x e(x\cdot u),\qquad
 R_j(v)=\widehat{F^j}(v)=\sum_{x_1+\cdots+x_j=v}\prod_i b_{x_i},\qquad
 A_j=\sup_{v\in\Z^2\setminus\{0\}}R_j(v).
\]
Here \(b\) is even, \(F\) is real and \(j\) is a positive integer. We count ordered tuples with repetitions, using weight \(\prod_i b_{x_i}\). A zero sum is \emph{minimal} if no nonempty proper subsum is zero. Denote the total weight of minimal \(m\)-term zero sums by \(D_m\) and the total weight of zero sums without any complete opposite pairing by \(U_m\).

Two elementary facts will be useful. A nonzero sum \(x+y=v\) on \(P_n\) has at most two ordered representations, since \(2x\cdot v=|v|^2\). Hence four-term zero sums pair. Also there are no odd-length zero sums. Indeed write \(n=4^a n_0\) with \(4\nmid n_0\). All coordinates are divisible by \(2^a\), by reduction modulo four at each step. On the reduced circle either the sum of the coordinates is odd everywhere or both coordinates are odd everywhere. Equivalently translation of the original torus by \(2^{-a-1}(1,1)\) or \(2^{-a-1}(1,0)\), respectively, reverses the sign of every wave. This symmetry also pairs positive with negative domains exactly \cite[Proposition 3 and Lemma 5]{Lena}, \cite[Theorem 2.3]{MT}.

\begin{proposition}[Concentration on a second equation]\label{prop:extra}
Fix an even \(m\ge6\). Suppose \(\delta\to0\) and \(D_m\ge\kappa>0\) along a sequence. Then, for each sufficiently late member, some equation \eqref{eq:second} carries minimal zero sums of weight at least \(\kappa'>0\), uniform along the sequence. Its coefficients may vary with the member.
\end{proposition}

We prove the proposition in Sections~\ref{sec:mass}--\ref{sec:cover}. Here we show why even one such equation suffices.

\begin{lemma}\label{lem:cross}
For every \(j\ge1\),
\begin{equation}\label{eq:cross}
 A_j^2\le U_{2j}+(2j-1)!!\,\delta^2,\qquad
 U_{2j}\ll_j\sum_{\ell=3}^{j}D_{2\ell}.
\end{equation}
\end{lemma}
\begin{proof}
For \(v\ne0\), square \(R_j(v)\) and negate the second tuple, preserving its weight. The resulting unpaired zero sums have weight at most \(U_{2j}\). In any complete pairing at least one pair crosses between the halves, since the first half sums to \(v\ne0\). Choose one such pair for each pairing. After all other pairs are fixed its value is forced and its weight is at most \(\delta^2\). Each other pair sums out at cost \(\sum b_x^2=1\).

Partition an unpaired zero sum into minimal zero sums. Some block has size at least six by the two elementary facts above. Sum over the possible locations of one such block. Its complement costs at most \(\int F^{2j-2\ell}\,du=O_j(1)\) by \eqref{eq:ZZ}, with cost one for the empty complement.
\end{proof}

\begin{lemma}\label{lem:holder}
For even \(m\ge6\), let \(\W_m(c)\) be the weight of minimal \(m\)-term zero sums satisfying \eqref{eq:second}. Then
\begin{equation}\label{eq:holder}
 \sup_{c\ \mathrm{nonconstant}}\W_m(c)
 \ll_m\max_{1\le j\le\lfloor m/3\rfloor} A_j.
\end{equation}
\end{lemma}
\begin{proof}
If there are just two distinct coefficients, the two equations force each class sum to vanish. Otherwise let \(I=\{i:c_i=d\}\) be a smallest class, of size \(j\le m/3\). Subtract \(d\sum x_i=0\). The remaining \(p=m-j\) entries satisfy
\(\sum_{i\notin I}(c_i-d)x_i=0\). In any contributing tuple they prescribe a nonzero sum for the missing \(j\) entries by minimality. Bound the completion weight by \(A_j\) before dropping all conditions on the remaining entries except the new equation. This gives
\[
 \W_m(c)\le A_j\!
 \sum_{\sum_{i\notin I}(c_i-d)x_i=0}\prod_{i\notin I}b_{x_i}
 \le A_j\norm F_p^p.
\]
For the last inequality let \(\Gamma\) be the discrete additive group generated by the lattices \((c_i-d)\Z[i]\), \(i\notin I\). Each injection \(x\mapsto(c_i-d)x\) induces a map \(\pi_i:\widehat\Gamma\to\T^2\) carrying Haar probability to Haar probability. Indeed every nontrivial character on the target pulls back to a nontrivial character. Orthogonality expresses the sum as \(\int_{\widehat\Gamma}\prod_{i\notin I}F(\pi_i t)\,dt\). Apply H\"older with all exponents \(p\), then \eqref{eq:ZZ}. No independence or lower bound on the separation of the coefficients is required.
\end{proof}

\begin{proposition}[Absolute pairing and Fourier decay]\label{prop:moments}
For diffuse coefficients, \(U_{2j}=o(1)\) and \(A_j=o(1)\) at every fixed \(j\ge1\). In particular
\begin{equation}\label{eq:moments}
 \int f_n^{2j}\,du=(2j-1)!!+o(1),\quad
 \int f_n^{2j+1}\,du=0,\quad
 \sup_{v\ne0}|\widehat{f_n^j}(v)|=o(1).
\end{equation}
\end{proposition}
\begin{proof}
Induct on the even order \(m\ge6\) to show \(D_m=o(1)\). At \(m=6\) we have \(A_1=\delta\) and \(A_2\le2\delta^2\) by pair uniqueness. Lemma~\ref{lem:holder} contradicts Proposition~\ref{prop:extra} on any subsequence where \(D_6\) stays positive. Thus the absolute unpaired weight at order six vanishes, using higher \emph{bounds} in \eqref{eq:ZZ} but no higher-order asymptotics. In general each \(j\le m/3\) has \(2j<m\). By \eqref{eq:cross} the lower orders give \(A_j=o(1)\) for every such \(j\), and the same contradiction proves the induction step. Now apply \eqref{eq:cross} at all orders.

In the expansion with coefficients \(a_x\), each complete pairing contributes one. Intersections of distinct pairings cost \(O_j(\sum_x b_x^4)=O_j(\delta^2)\) in absolute weight, since two pair variables must agree up to sign. All other terms cost at most \(U_{2j}\). The odd moments vanish by the translation symmetry, and \(R_j(v)\) majorizes the Fourier coefficient in modulus.
\end{proof}

In particular the sixth moment tends to \(15\). At order four the exact identity
\begin{equation}\label{eq:four}
 \int f_n^4\,du=3-3\sum_x |a_x|^4
\end{equation}
follows because each of the three pairwise intersections contributes \(\sum |a_x|^4\), with no triple intersection at positive energy. Weak convergence to a standard Gaussian implies \(3\le\liminf_n\int f_n^4\,du\) by truncation. Thus \(\delta_n^4\le\sum|a_x|^4\to0\) without any arithmetic assumption. Conversely \eqref{eq:moments} gives weak Gaussian convergence for Haar sampling by moment determinacy.

\section{Positive weight controls the primes of all summands}\label{sec:mass}
Fix \(m\) and the sequence in Proposition~\ref{prop:extra}. Write \(W(E)\) for the unnormalized weight of minimal tuples satisfying \(E\). Our first estimate uses the same pair orthogonality as \cite[(5.5)]{ZZ}, now with \eqref{eq:ZZ} available at higher exponents.

\begin{lemma}\label{lem:pair}
For distinct positions \(i,j\) and any \(E\subset P_n^2\),
\begin{equation}\label{eq:pair}
 W\{(x_i,x_j)\in E\}\le K_m \sqrt{(\nu\otimes\nu)(E)},\qquad
 K_m=\sqrt{2}\,C_{2m-4}^{\,m-2}.
\end{equation}
\end{lemma}
\begin{proof}
Let \(P_E(v)=\sum_{(x,y)\in E,\ x+y=v} b_x b_y\) for \(v\ne0\) and \(P_E(0)=0\). A minimal tuple cannot have \(x_i+x_j=0\). Pair uniqueness gives \(\sum_v P_E(v)^2\le2(\nu\otimes\nu)(E)\). The desired weight is at most \(\sum_v P_E(v)R_{m-2}(-v)\). Use Cauchy--Schwarz, Parseval in the form \(\norm{R_{m-2}}_2=\norm F_{2m-4}^{m-2}\), and \eqref{eq:ZZ}.
\end{proof}

For each split rational prime \(p\mid n\) choose \(p=\pi_p\bar\pi_p\) in \(\Z[i]\) and let \(a_p(x)\) denote the \(\pi_p\)-valuation of \(x\), setting \(a_p(x)=0\) at split primes away from \(n\). The exponent at \(\bar\pi_p\) is \(v_p(n)-a_p(x)\). The inert and ramified factors are common to every point. Use absolute logarithmic height and the pseudometric of \cite[(2.2)--(2.3)]{ZZ},
\begin{equation}\label{eq:height}
 d(x,y)=h(x/y)=\frac12\sum_{p\ \mathrm{split}} |a_p(x)-a_p(y)|\log p.
\end{equation}
The formula follows by counting the denominator valuations, as \(|x/y|=1\). For \(z\in\Q(i)^\times\), let \(\Supp(z)\) consist of the rational primes below nonzero valuations of \(z\), and put \(w(S)=\sum_{p\in S}\log p\). Thus \(w(\Supp(x/y))\le2d(x,y)\).

At each \(p\), the minimum and maximum among the \(a_p(x_i)\) in a zero sum both occur at least twice \cite[Lemma 2.1]{ZZ}. A unique minimum is impossible at \(\pi_p\), and the conjugate prime handles the maximum. In particular for any \(y\in P_n\), writing \(d_i=d(x_i,y)\), we have
\begin{equation}\label{eq:extrema}
 d_i\le\sum_{j\ne i}d_j .
\end{equation}
At each prime any positive or negative displacement from \(a_p(y)\) is matched or exceeded in that direction by another summand.

\begin{lemma}[One height scale]\label{lem:scale}
For all sufficiently late members there are \(y\in P_n\), \(H\ge1\) and a family of minimal tuples of weight bounded below independently of \(n\) such that
\begin{equation}\label{eq:scale}
 d(x_i,y)\le2H\quad(1\le i\le m),\qquad
 H/2\le D:=\max_{i,j}d(x_i,x_j)\le4H.
\end{equation}
Moreover \(H\to\infty\).
\end{lemma}
\begin{proof}
Let \(B(x,r)\) be a closed ball for \(d\). Under \(\nu\otimes\nu\) the event \(\nu(B(x,d(x,z)))<a\) has probability at most \(a\), since for fixed \(x\) the offending balls are nested. Hence the tuples with \(\nu(B(x_1,D))<a\) cost at most \(K_m\sqrt a\) by \eqref{eq:pair} applied to the first two positions. Choose \(a>0\) so this is at most \(\kappa/4\). Also \(W\{D\le T\}=o(1)\) for every fixed \(T\). Indeed only boundedly many ratios in \(\Q(i)\) have height at most \(T\), by \eqref{eq:height}, and each point has mass at most \(\delta^2\) under \(\nu\). Apply \eqref{eq:pair} again.

Retain tuples with \(D>2\) and ball mass at least \(a\). Averaging over \(y\sim\nu\) gives one \(y\) belonging to \(B(x_1,D)\) on a subfamily of weight at least \(a\kappa/2\). There \(D/2\le M:=\max_i d_i\le2D\). By \eqref{eq:extrema} at least two positions have distances in \([M/(m-1),M]\).

Group by \(2^k\le M<2^{k+1}\). The two positions both belong to
\[
 B_k=\{x:2^k/(m-1)\le d(x,y)<2^{k+1}\}.
\]
These bands have overlap at most a constant \(L_m\). The product mass of \(\bigcup_{\nu(B_k)<t} B_k^2\) is at most \(\sum_{\nu(B_k)<t}\nu(B_k)^2\le L_m t\). Apply \eqref{eq:pair} once to this union for each position pair. Taking square roots separately for each band would lose the small factor. The total loss is at most \(\binom m2 K_m\sqrt{L_m t}\). Choose \(t>0\) small enough to retain weight at least \(a\kappa/4\). At most \(L_m/t\) bands remain, so one group has weight bounded below. Taking \(H=2^k\) gives \eqref{eq:scale}. The bound on \(W\{D\le T\}\) forces \(H\to\infty\).
\end{proof}

\begin{lemma}[Common prime sets]\label{lem:primes}
On a further subfamily of weight bounded below there are finite sets \(S_s\) of rational primes, common to the whole subfamily, such that simultaneously for \(s=1,2,\ldots\),
\begin{equation}\label{eq:support}
 w(S_s)\le B_s H,\qquad
 w\left(\left(\bigcup_{i=1}^m\Supp(x_i/x_1)\right)\setminus S_s\right)
 \le\eta_s H .
\end{equation}
The constants \(B_s>0\) and \(\eta_s\downarrow0\) are independent of \(n\).
\end{lemma}
\begin{proof}
With \(H,y\) from Lemma~\ref{lem:scale} put
\[
 E_p=\{x:d(x,y)\le2H,\ p\in\Supp(x/y)\},\qquad u_p=\nu(E_p).
\]
Then \(\sum_p u_p\log p\le4H\) by \eqref{eq:height}. Hence \(S(t)=\{p:u_p\ge t\}\) has weight at most \(4H/t\). Two independent \(\nu\)-samples share, outside \(S(t)\), an expected weight of primes at most \(\sum_{u_p<t}u_p^2\log p\le4tH\), counting \(p\) when both samples lie in \(E_p\).

For each prime in the union in \eqref{eq:support} the valuations are nonconstant. At least one extreme differs from \(a_p(y)\), and it occurs twice. Thus at least two summands belong to \(E_p\). If the weight off \(S(t)\) exceeds \(\eta H\), some pair shares more than \(\eta H/\binom m2\) there. Markov's inequality under product sampling followed by \eqref{eq:pair} bounds the lost tuple weight by \(O_m(\sqrt{t/\eta})\). Take \(\eta_s=2^{-s}\), \(t_s=b_0\,2^{-3s}\), \(S_s=S(t_s)\) and \(B_s=4/t_s\). Choosing \(b_0>0\) sufficiently small makes the sum of the losses less than half the weight in Lemma~\ref{lem:scale}.
\end{proof}

\section{A homogeneous cover using all ratios}\label{sec:cover}
We use the following empty-boundary height inequality \cite[Theorem V0]{ZZ}, obtained from \cite[Theorem A]{OAI} by taking the divisor empty. For a smooth geometrically integral projective variety \(X\) over a number field \(K\), an ample line bundle \(A_X\), an integer \(r\ge1\) and \(\epsilon>0\), there exist a proper closed subset and a constant such that off this subset
\begin{equation}\label{eq:V0}
 h_{K_X}(P)\le d_{\rm ar}(K(P))+\epsilon h_{A_X}(P)+O(1),
 \qquad d_{\rm ar}(E)=\frac{\log|\operatorname{Disc}(E)|}{[E:\Q]}
\end{equation}
for all \(P\in X(\Qb)\) of degree \([K(P):K]\le r\). Here \(K_X\) is the canonical bundle. Indeed, a projective variety is proper, an ample bundle is big and the truncated counting term vanishes for the empty divisor. It suffices to use positive rational \(\epsilon\). A smaller rational tolerance gives the displayed form since \(h_{A_X}\) is bounded below. We need no effectiveness.

\begin{proposition}[Homogeneous cover]\label{prop:cover}
Fix \(m\ge6\), \(0<c<C\), and positive sequences \((B_s),(\eta_s)\) with \(\eta_s\to0\). For \(H\ge1\), \(n\ge1\) and a common choice of sets \(S_s\) as in \eqref{eq:support}, consider all minimal tuples in \(P_n^m\) satisfying \eqref{eq:support} and \(cH\le D\le CH\). They are covered by a bounded number of equations \eqref{eq:second}, with the bound depending only on the fixed data.
\end{proposition}

With \(c=1/2,C=4\), Lemmas~\ref{lem:scale} and~\ref{lem:primes} give positive weight on a family to which the proposition applies. One of the boundedly many equations thus carries weight bounded below, proving Proposition~\ref{prop:extra}.

We adapt the proof of Zhang and Zhang \cite[Sections 6--8]{ZZ}. Their Theorem B leaves two summands free of the support hypothesis. Here \eqref{eq:support} includes \emph{all} summands. We can therefore keep all ratios \(x_i/x_1\) in their logarithmic derivative argument. We give the details to isolate two points. The copying argument works with a different definition of small sets, and the enlarged list still satisfies the joint discriminant estimate \eqref{eq:disc}. With these in place we can split the linear sum itself into multiplicative classes.

\subsection{Generic tuples over moving coefficients}
Suppose the least numbers of equations are unbounded. Bounded diameters give only finitely many possible values for \(x_2/x_1\), each giving one admissible equation. We can therefore take nonempty finite families \(\X_k\) as in the proposition with \(H_k\to\infty\) and minimum covering numbers tending to infinity.

Fix a nonprincipal ultrafilter \(\U_0\) on the positive integers. On \(I=\{(k,x):x\in\X_k\}\) call a set small if its sections are coverable by at most some fixed number of equations \eqref{eq:second} for \(\U_0\)-almost all \(k\). The equations can depend on \(k\). Small sets form a proper ideal by subadditivity. Extend their complements to an ultrafilter \(\U\), which projects to \(\U_0\) and contains no small set. Throughout, an assertion holds almost everywhere if its truth set belongs to the relevant ultrafilter. Write \(H=H_k\) and interpret \(o(H)\) by requiring the bound by every positive multiple of \(H_k\) almost everywhere, separately for each multiple.

In the algebraically closed field \(\mathcal K=\prod_\U\Qb\), take the subfields
\[
\begin{aligned}
 B&=\{[b_k]: b_k\text{ depends only on }k,\ \deg b_k=O(1),\ h(b_k)=O(H)\},\\
 L&=\{[u_{k,x}]:\deg u_{k,x}=O(1),\ h(u_{k,x})=o(H)\},\qquad C_0=B\cap L.
\end{aligned}
\]
Degrees here are over \(\Q\). As in \cite[Section 6.1]{ZZ}, field closure follows by height inequalities and the degree bound on composita. Both fields are algebraically closed. Indeed a polynomial of fixed degree splits coordinatewise, with root heights bounded by the projective coefficient height plus a constant \cite[(2.1)]{ZZ} and root degrees bounded by the polynomial degree times the coefficient field degree. For \(B\) choose the roots depending only on \(k\). The intersection is then algebraically closed too. Denote by \(z_i\) the class of \(x_i/x_1\), and set
\[
 Z=(z_1,\ldots,z_m),\qquad \mathcal F=\operatorname{acl}_{\mathcal K} B(L,Z).
\]
Each entry of \(Z\) has degree at most two and height \(O(H)\). In fact the diameter bounds give
\[
 \tfrac c2 H\le\max_i h(z_i)\le CH
\]
on representatives, by the triangle inequality through \(x_1\). Thus some \(z_i\) lies outside \(L\), since the list is finite.

We recall the copying step of \cite[Lemma 6.1]{ZZ}. For any finite tuple \(v\) of bounded-degree elements of height \(O(H)\) let \(Y\) be its affine locus over \(B\), cut out by all polynomial relations on \(v\) with coefficients in \(B\). For any fixed \(N\) one can choose an ultrafilter on the tuples \((k,x^{(1)},\ldots,x^{(N)})\), \(x^{(\ell)}\in\X_k\), with each marginal \(\U\), so that the \(N\) copies of \(v\) are generic on \(Y^N\) over the same \(B\). Indeed the copies of each \([b_k]\in B\) agree, since they all use the same index \(k\). Genericity means that every polynomial over \(B\) nonzero on the product has nonzero value on the copies in the new ultraproduct.

Here is why the new small sets cause no change. Fix \(E\in\U\) where the bounds on representatives hold, and take monomials forming a \(B\)-basis of polynomial functions on \(Y\) up to any fixed degree. For \(\U_0\)-almost all \(k\) their evaluation vectors on \(E_k\) span the full coordinate space over \(\Qb\). Otherwise a maximal independent selection and a pivot minor give, by signed minors, a nonzero annihilator on a full set of indices. Its entries use boundedly many evaluations in fixed polynomial expressions, so they define elements of \(B\), contrary to independence. Products of the monomials give the tensor product basis in the corresponding degree ranges on \(Y^N\). After restricting \(E\) for the finitely many identities in any such expansion, the spanning property gives a nonzero evaluation for each nonzero polynomial function on \(Y^N\). For finitely many nonvanishing requirements use their product, nonzero since \(Y\) is geometrically integral. Intersect finitely many marginal requirements in \(E\). This proves the finite intersection property and hence the copying assertion, without any further use of the form of the cover.

\subsection{The derivative estimate with the enlarged list}
Choose a transcendence basis of \(\mathcal F/B\) from \(L^\times\cup Z\). For each basis member let \(\partial\) be the \(B\)-derivation sending it to itself and all other members to zero. These extend uniquely through algebraic extensions in characteristic zero. Their joint constants are \(B\), since differentials of the basis form a basis of relative differentials and an element transcendental over \(B\) can itself be included in a transcendence basis.

\begin{lemma}[Zhang--Zhang derivative argument]\label{lem:deriv}
For every such \(\partial\),
\[
 \partial L\subset L,\qquad \partial z_i/z_i\in L\quad (1\le i\le m).
\]
\end{lemma}
\begin{proof}
We follow \cite[Proposition 7.1, (7.1)--(7.7)]{ZZ}. The idea is to repeat a putatively large logarithmic derivative \(N\) times, keeping fixed the parameters of its algebraic equation. Its height enters \(N\) times on the left of \eqref{eq:div}, while the prime sets \(S_s\) enter just once on the right of \eqref{eq:disc}.

\smallskip\noindent\emph{The moving coefficients.}
Fix \(y\in L^\times\cup Z\). If \(y\) belongs to the basis or to \(B\), then \(\partial y/y\) is zero or one. Otherwise take a finite basis sublist \(t=(t_1,\ldots,t_q)\) such that \(y\) is algebraic over \(B(t)\), with the differentiated variable first. Clear denominators in the minimal polynomial of \(y\) over \(B(t)\), writing the resulting equation as \(P(b;t,y)=0\) with coefficient list \(b\) in \(B^\times\). By separability,
\[
 A=\frac{\partial y}{y}=-\frac{t_1P_{t_1}(b;t,y)}{yP_y(b;t,y)} .
\]
It follows that \(\deg A=O(1)\) and \(h(A)=O(H)\). If \(A\notin L\), then \(h(A)\ge\alpha H\) almost everywhere for some \(\alpha>0\). Fix this lower bound for a contradiction.

\smallskip\noindent\emph{The fixed variety.}
Take \(N\) generic copies of \((t,y)\). The marginal property preserves the lower bound for every \(A_\ell\) simultaneously. Inside the new ultraproduct consider the field
\[
 T_N=\Qb\big(b,(t^{(\ell)},y^{(\ell)})_{1\le\ell\le N}\big),
\]
where \(\Qb\) denotes the diagonal constants. Choose a transcendence basis \(\beta_1,\ldots,\beta_d\) of \(\Qb(b)/\Qb\) from the entries of \(b\). Algebraic independence of \(t\) over \(B\) makes the projection of the locus onto the \(t\)-coordinates dominant. The same holds on its \(N\)-fold product, so all the copied \(t\)'s are jointly algebraically independent over \(B\). Hence the \(\beta_j\) and these \(Nq\) elements form a transcendence basis of \(T_N/\Qb\).

Let \(\mathcal G\) list the \(\beta_j\) and all copied \(t_a,y\). In the ultraproduct adjoin to \(T_N\) one \(e\)-th root of each entry of \(\mathcal G\), for fixed \(e\ge1\). As in \cite[Section 7.2]{ZZ}, take a smooth projective model \(X\) of this field on which all \(f\in\mathcal G\) and \(A_\ell\) define morphisms to \(\mathbb P^1\), by graph closure and resolution in characteristic zero. The model, maps and projective embedding descend to a number field \(K\). The model is geometrically integral.

The field inclusion gives a generic point of \(X\) over \(\Qb\). Its coordinates on a chart are fixed rational expressions in \(b\), the copies and the roots. Include the finitely many algebraic constants in \(K\). The chart equations and any prescribed finite list of nonvanishings at the generic point hold almost everywhere on representatives. Thus the specialized algebraic points \(P_*\) avoid any fixed proper closed subset almost everywhere. Since \(h(f^{1/e})=h(f)/e\), we have
\[
 [K(P_*):\Q]=O_{N,e}(1),\qquad
 h_{A_X}(P_*)\le C_{N,e}H+O_{N,e}(1)
\]
for the hyperplane bundle \(A_X\), with the original equation fixed. We henceforth use the same symbols for functions and their specialized values.

\smallskip\noindent\emph{The canonical height.}
On \(X\) take the nonzero top form
\[
 \omega=\bigwedge_{j=1}^d d\log\beta_j\ \wedge\
          \bigwedge_{\ell=1}^N\bigwedge_{a=1}^q d\log t_a^{(\ell)} .
\]
In the copies indexed by any \(J\subset\{1,\ldots,N\}\) replace \(d\log t_1^{(\ell)}\) by \(d\log y^{(\ell)}\). The result is \((\prod_{\ell\in J}A_\ell)\omega\), since derivatives of \(b\) lie in the span of the \(d\beta_j\) and the other terms repeat a factor. All these forms have at most simple poles on the reduced union \(D_0\) of the zero and pole divisors of \(\mathcal G\), and are regular elsewhere. Indeed at a prime divisor with uniformizer \(\pi\) the only polar terms are multiples of \(d\pi/\pi\). Taking \(J\) at each divisor to consist exactly of the indices for which \(A_\ell\) has a pole there gives
\[
 \operatorname{div}(\omega)+D_0\ge\sum_{\ell=1}^N A_\ell^*[\infty],
 \qquad eD_0\le\sum_{f\in\mathcal G} f^*([0]+[\infty]).
\]
The second inequality follows from the adjoined roots. By functoriality, additivity and the lower bound for effective divisor heights off their supports \cite[Section 7.2, (7.6)]{ZZ},
\begin{equation}\label{eq:div}
 \sum_{\ell=1}^N h(A_\ell)
 \le h_{K_X}(P_*)+\frac{C_N}{e}H+O_{N,e}(1),
\end{equation}
where \(C_N\) bounds \(2\sum_{f\in\mathcal G}h(f)/H\) before choosing \(e\).

\smallskip\noindent\emph{The discriminant.}
The estimate of \cite[Lemma 7.2 and (7.7)]{ZZ} uses two facts. For a nonzero algebraic number of bounded degree the primes of ramification or of nonzero valuation have total weight \(O(1+h)\). For a number field \(E\) of bounded degree ramified only over a set \(S\), its normalized log discriminant is at most \(w(S)+O(1)\), with coefficient one. Both implicit constants may depend on the degree bound. In the second estimate, a prime larger than that bound is tame. With ramification indices \(e_v\) and residue degrees \(f_v\) its multiplier of \(\log p\) is \(\sum_{v\mid p}(e_v-1)f_v/[E:\Q]\le1\). The finitely many smaller primes contribute a bounded error. Enlarge \(K(P_*)\) to the field generated by \(K,i,b\), the copies and the chosen roots. Normalized log discriminant can only increase by the tower formula. Outside primes dividing \(e\), adjoining an \(e\)-th root of a unit preserves unramifiedness over unramified local fields. The same holds for composita of unramified extensions.

The parameters \(b\) cost at most \(C_b H+O_b(1)\) once, independently of \(s,N,e\). Copied elements from \(L\) cost \(o(H)\) for fixed \(N\). The remaining copied elements are ratios in \(\Q(i)^\times\). For each fixed \(s\), \eqref{eq:support} puts their joint support in the union of a single \(S_s\) and \(N\) additional sets of weight at most \(\eta_s H\) each. All copies use the same \(S_s\) because they share \(k\). The primes dividing \(2e\operatorname{Disc}(K)\) cost a fixed amount. Consequently
\begin{equation}\label{eq:disc}
 d_{\rm ar}(K(P_*))\le (C_b+B_s+N\eta_s)H+o_{N,e}(H)+O_{N,e}(1).
\end{equation}
This is the step requiring control of the enlarged list.

\smallskip\noindent\emph{Parameter choices.}
Apply \eqref{eq:V0} for this fixed model and degree bound, avoiding the resulting exceptional set by genericity. Combining with \eqref{eq:div}--\eqref{eq:disc} and dividing by \(NH\) gives
\[
 \alpha\le (C_b+B_s)/N+\eta_s+C_N/(Ne)+\epsilon C_{N,e}/N+o(1).
\]
Choose \(s\), then \(N\), then \(e\), then \(\epsilon\) to make each corresponding term less than \(\alpha/5\), starting with \(\eta_s\). The final error is smaller than \(\alpha/5\) almost everywhere, a contradiction. Thus \(A\in L\). For \(y\in L^\times\) multiplication by \(y\) finishes the proof.
\end{proof}

\subsection{Splitting the zero sum}
\begin{proof}[Proof of Proposition~\ref{prop:cover}]
We use the separation argument of \cite[Lemma 8.1 and proof of Lemma 8.2]{ZZ}. First, a \(C_0\)-independent list in \(B\) is independent over \(L\). Otherwise take a minimal dependent sublist, normalize one coefficient to one and differentiate the relation. Lemma~\ref{lem:deriv} gives a new \(L\)-relation missing that term. Minimality forces every differentiated coefficient to vanish, for every derivation. The original coefficients therefore lie in \(B\cap L=C_0\), a contradiction.

In a minimally dependent sublist of the \(z_i\) over \(L\) take a relation \(\sum_i u_i z_i=0\), with \(u_i\in L^\times\). Differentiate to obtain the same terms multiplied by \(\partial u_i/u_i+\partial z_i/z_i\in L\). The relation space is one-dimensional, so these factors agree across the sublist. Hence every quotient \(u_i z_i/(u_j z_j)\) is a joint constant in \(B^\times\). The sublist lies in a single class modulo \(B^\times L^\times\). Any \(L\)-relation splits into relations in the separate classes, by subtracting multiples of minimal relations to eliminate one term at a time.

Now apply this directly to \(\sum_i z_i=0\). A nonempty proper subsum cannot vanish, since that would specialize to a forbidden subsum on a member of \(\U\). All terms thus lie in the class of \(z_1=1\). Write \(z_i=b_i' u_i\) with \(b_i'\in B^\times,\ u_i\in L^\times,\ b_1'=u_1=1\). Their base factors \(b_i'\) span a space of dimension \(d'\ge2\) over \(C_0\). Otherwise \(b_1'=1\) would imply \(b_i'\in C_0\) for every \(i\), forcing all \(z_i\) into \(L\).

Use the projection in \cite[proof of Theorem B, just before (8.5)]{ZZ} on the full sum. In a \(C_0\)-basis \(\gamma_1,\ldots,\gamma_{d'}\) write \(b_i'=\sum_h a_{hi}\gamma_h\). Independence over \(L\) gives \(\sum_i a_{hi}u_i=0\) for every \(h\). Thus the rows of
\[
 \left(\frac{a_{hi}}{b_i'}\right)_{h,i}
\]
give \(B\)-relations on the \(z_i\). This matrix has rank \(d'\), since column scaling preserves rank. Since the constant rows form a line, some row is nonconstant. Represent its entries by algebraic numbers depending only on \(k\). The set where the row remains nonconstant and the relation holds belongs to \(\U\). But multiplying by \(x_1\) exhibits one equation \eqref{eq:second} covering the whole section for each such \(k\). This makes the set small, a contradiction.
\end{proof}

\section{The range of a direct unit-equation count}\label{sec:rank}
There is a shorter argument for many coefficients. It clarifies which sparse supports are already accessible by the method proposed in \cite[Lemma 5 and Remark 1]{Bou}, also discussed in \cite[Remark 1.2]{SaM}. Let \(r\) be the rank modulo torsion of the subgroup of \(\Q(i)^\times\) generated by all ratios of occupied frequencies. Fix an even \(m\ge6\) and suppose \(\delta\to0\). For a minimal \(m\)-tuple with positive weight let \(z_i=x_i/x_1\). Then
\[
 -\sum_{i=2}^m z_i=1
\]
is a nondegenerate unit equation in a direct product of rank \((m-1)r\). For each solution the common multiplier costs at most
\[
 \sum_{x\in P_n}\prod_{i=1}^m b_{z_i x}
 \le\delta^{m-2}\sum_{x\in P_n} b_x b_{z_2x}\le\delta^{m-2}
\]
by injectivity and Cauchy--Schwarz, extending by zero off the circle.

Evertse, Schlickewei and Schmidt \cite[Theorem 1.1]{ESS} bound the number of patterns by \(\exp(O_m(r+1))\). This proves \(D_m=o(1)\) for \(r=o(\log(1/\delta))\). Goel's preprint \cite[Theorems 1.1 and 2.1]{Goel} assumes the \emph{effective truncated} height inequality of \cite[Theorem A]{OAI}, including its boundary term. Under this stronger input his Theorem 1.1 over the degree-two field \(\Q(i)\) gives, for any fixed rational \(\epsilon>0\),
\begin{equation}\label{eq:rank}
 D_m\le C_{m,\epsilon}\exp(\epsilon(m-1)r)\delta^{m-2}.
\end{equation}
Taking \(\epsilon\) small at each order suffices for \(r=O(\log(1/\delta))\). Only these rank comparisons use the stronger input. Either count, in its range, gives \(U_{2j}=o(1)\) by summing over partitions into minimal blocks. Pairs cost one and every unpaired tuple has a block of even size \(m\ge6\), of total weight \(D_m=o(1)\). Thus the first bound in \eqref{eq:cross} and the pairing calculation give Proposition~\ref{prop:moments} without \eqref{eq:ZZ}. Fixed linear combinations of translates only multiply the amplitudes by bounded factors.

Writing \(N=|P_n|\), factorization gives \(N=4\prod_{p\mid n,\ p\equiv1\bmod4}(v_p(n)+1)\) and \(r\le\log_2(N/4)\). Thus when \(N\to\infty\), \eqref{eq:rank} covers \(\delta\le N^{-c}\) for every fixed \(c>0\). Counting the \(N\) first entries without weights, Goel's bound gives \(O_{m,\eta}(N^{1+\eta})\) ordered minimal tuples on a full circle for each \(\eta>0\).

Even a separate rank bound for each amplitude range suffices. Suppose each nonempty \(E_k=\{x:2^{-k-1}<b_x\le2^{-k}\}\) has ratio rank at most \(C(k+1)\). Fix levels \(k_1,\ldots,k_m\) with maximum \(K\). Their union has rank at most \(mC(K+1)+m-1\), adjoining one ratio per extra level. Goel's bound gives \(O_{m,C}(2^{K/2})\) patterns for small \(\epsilon\). Gain \(2^{-K}\) from one maximal-level entry and sum the multiplier by Cauchy--Schwarz on two others. Summing \(O_{m,C}((K+1)^m2^{-K/2})\) over \(K\) gives \(o(1)\) as the lowest occupied level tends to infinity.

\begin{example}[Sparse isotropic spectra of large rank]\label{ex:walsh}
Take \(q=2^d\). Index \(q-1\) distinct split primes other than \(5\) by \(t\in\F_2^d\setminus\{0\}\), writing \(p_t=\pi_t\bar\pi_t\). For \(y\in\F_2^d\), let \(x_y\) be the product taking \(\pi_t\) if \(y\cdot t=0\) and \(\bar\pi_t\) otherwise. On the circle of squared radius \(5^d\prod_t p_t\), take equal magnitudes on
\begin{equation}\label{eq:walsh}
 \pm x_y(2+i)^{d-j}(2-i)^j,\qquad 0\le j\le d .
\end{equation}
These are \(M=2q(d+1)\) distinct frequencies by factorization, so \(\delta=M^{-1/2}\), while \(N=4(d+1)2^{q-1}\). The angular measures tend to uniform measure as \(d\to\infty\), since the ratio \((2-i)/(2+i)\) has infinite order by valuation at \(2+i\). For every fixed nonzero angular Fourier mode its average over \(j\) tends to zero by a geometric sum, uniformly in the starting direction.

The \(q\) binary rows \((y\cdot t)_{t\ne0}\) are affinely independent over \(\Q\). Replacing each bit \(b\) by \(1-2b\) and adjoining a constant column gives the orthogonal Walsh rows. Valuations of ratios recover row differences up to sign. Hence even a subset of ratio rank \(r'\) can involve at most \(r'+1\) labels \(y\). Keeping mass \(1-o(1)\) requires rank at least \((1-o(1))q-1\), far beyond \(O(\log M)\).

Fix the sign and \(j\). Six distinct labels summing to zero over \(\F_2^d\) pass the repeated-extrema test, since every column has an even number of ones (Figure~\ref{fig:walsh}). There are \(q^5-O(q^4)\) ordered choices, since five labels determine the sixth and each coincidence costs one degree of freedom. This exceeds the sixth-moment scale \(M^3\). The test is only necessary. Proposition~\ref{prop:moments} controls the actual complex relations, with arbitrary phases respecting reality.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.77cm,y=.44cm,font=\small]
\node[anchor=east,deep] at (.28,1.63) {$t$};
\node[anchor=east,deep] at (-.68,-2.5) {$y$};
\foreach \t [count=\j] in {0001,0010,0011,0100,0101,0110,0111,1000,1001,1010,1011,1100,1101,1110,1111}{
 \node[font=\scriptsize\ttfamily,deep] at (\j,1.63) {\t};
}
\draw[deep!40] (.52,1.04)--(15.48,1.04);
\foreach \y [count=\i from 0] in {0000,0001,0010,0100,1000,1111}{
 \node[anchor=east,font=\footnotesize\ttfamily,deep] at (.28,-\i) {\y};
}
\foreach \j in {1,...,15}{
  \pgfmathtruncatemacro{\h}{mod(\j,2)+mod(floor(\j/2),2)+mod(floor(\j/4),2)+floor(\j/8)}
  \foreach \i in {0,...,5}{
    \pgfmathtruncatemacro{\bit}{ifthenelse(\i==0,0,ifthenelse(\i==5,mod(\h,2),mod(floor(\j/pow(2,\i-1)),2)))}
    \ifnum\bit=1
      \fill[sea] (\j-.47,-\i-.45) rectangle (\j+.47,-\i+.45);
    \else
      \fill[pale] (\j-.47,-\i-.45) rectangle (\j+.47,-\i+.45);
    \fi
  }
  \pgfmathtruncatemacro{\countdark}{\h+mod(\h,2)}
  \node[font=\footnotesize,deep] at (\j,-6.33) {\countdark};
}
\draw[deep!40] (.52,-5.70)--(15.48,-5.70);
\node[anchor=east,deep] at (.28,-6.33) {\(\#\bar\pi_t\)};
\end{tikzpicture}
\caption{Example~\ref{ex:walsh} for \(d=4\). A dark cell selects \(\bar\pi_t\). The six row labels sum to zero in \(\F_2^4\), forcing the bottom counts to be even. Here each conjugate occurs at least twice per column.}
\label{fig:walsh}
\end{figure}

\section{Local fields and total variation}\label{sec:weak}

\subsection{Fixed sampling laws}
For a probability density \(\rho\in L^2(du)\), \eqref{eq:moments} gives the same limiting moments of \(f_n\) under \(\rho\,du\) as under \(du\). Indeed each fixed trigonometric polynomial tests only finitely many Fourier coefficients, and the error of approximating \(\rho\) in \(L^2\) is controlled by \(\norm{f_n^j}_2=O_j(1)\). This proves the moment assertion of Theorem~\ref{thm:values}.

Suppose now that \(\mu_n\Rightarrow\mu\). First take \(\rho\) bounded. For fixed \(t_j\in\R\) and points \(y_j\in\R^2\), the real linear combination \(\sum_j t_j g_{n,U}(y_j)\) has coefficients
\[
 a_x\sum_j t_j e(x\cdot y_j/\sqrt n).
\]
The Haar variance converges by \eqref{eq:cov} to that of the corresponding Gaussian combination. If the limit is positive, normalization by the Haar standard deviation preserves diffuseness, so the preceding moment argument applies. If it is zero the combination tends to zero in \(L^2(\rho\,du)\) by domination. This gives finite-dimensional convergence by the Cram\'er--Wold theorem.

Each derivative of order \(j\) in \(y\) has expected square at most \((2\pi)^{2j}\norm\rho_\infty\) by Parseval. On a fixed square this gives a uniform expected squared Sobolev norm of order \(s+2\). Compact embedding into \(C^s\) gives tightness and point evaluations determine the law. The same argument yields smooth versions of \(G_\mu\). Indeed differentiating its Gaussian spectral integral in mean square gives derivatives with the same bounds for \(\rho=1\), which are weak derivatives almost surely by integration against test functions and Fubini. Sobolev embedding on increasing squares gives the smooth version, satisfying \(-\Delta G_\mu=4\pi^2G_\mu\) by spectral support. Finally, approximation of an arbitrary fixed probability density by bounded densities in \(L^1\) controls the error for every bounded functional uniformly in \(n\). This proves the local convergence in Theorem~\ref{thm:field}, also when \(\mu\) has atoms.

\subsection{Regularization}
We use integration by parts away from rank loss. Compare the general total variation criterion of Bally and Caramellino \cite[Theorem 2.8]{BC}, the mollification estimate of Bally, Caramellino and Poly \cite[Lemma 3.1, (3.6)]{BCP}, and the use of derivative nondegeneracy for random trigonometric polynomials by Angst and Poly \cite[Theorem 5 and Section 2.4]{AP}. Here the role of the small determinant event is played by a cutoff on the normalized derivative. The short torus proof below uses only an \(L^1\) bound on normalized second derivatives.

\begin{lemma}\label{lem:tv}
Let \(H_n:\T^2\to\R^d\), \(1\le d\le2\), be smooth, \(k_n\ge1\), and \(A_n=DH_n/k_n\). Suppose
\[
 \sup_n\int |D^2H_n|/k_n^2\,du<\infty.
\]
Under a fixed smooth probability density \(\rho\), suppose \(H_n(U)\Rightarrow P\), with \(P\) absolutely continuous, and \(A_n(U)\Rightarrow A\), with \(A\) of full row rank almost surely. Then \(\dtv(\Law(H_n(U)),P)\to0\).
\end{lemma}
\begin{proof}
Given \(\epsilon>0\), choose a smooth cutoff \(0\le\chi\le1\) compactly supported in the full-row-rank locus with \(\E(1-\chi(A))<\epsilon\), by inner regularity. Extend \(B(M)=\chi(M)M^\tr(MM^\tr)^{-1}\) by zero. Both \(B\) and its derivative are bounded and \(MB(M)=\chi(M)I_d\). For smooth compactly supported \(\psi\) bounded by one, \(v\in\R^d\) and \(0\le t\le1\),
\[
 \int \rho\,\chi(A_n)\nabla\psi(H_n+tv)\cdot v\,du
 =-\frac1{k_n}\int \psi(H_n+tv)\operatorname{div}(\rho B(A_n)v)\,du .
\]
The right side is bounded by \(C_{\rho,\chi}|v|\) using the hypothesis on \(D^2H_n\). Integrate in \(t\) and discard the remaining part of the test difference at cost \(2\E(1-\chi(A_n(U)))\). Let \(\lambda_n=\Law(H_n(U))\), and let \(\eta_r\) be a smooth probability mollifier supported in a ball of radius \(r\). Averaging the translation estimate yields
\[
 \limsup_n\dtv(\lambda_n,\lambda_n*\eta_r)\le 2\epsilon+C_{\rho,\chi}r.
\]
Smooth compactly supported tests suffice by regularity. At fixed \(r\) the convolved densities converge pointwise by weak convergence, hence in \(L^1\) by Scheff\'e's lemma. Also \(P*\eta_r\to P\) in total variation by translation continuity of its density. Send \(r\downarrow0\), then \(\epsilon\downarrow0\).
\end{proof}

\subsection{The two marginals}
Take \(k_n=2\pi\sqrt n\). Both \(H_n=f_n\) and \(H_n=V_n\) satisfy the derivative bound of Lemma~\ref{lem:tv} by Parseval, since normalized frequencies have norm one. Work first along \(\mu_n\Rightarrow\mu\) with smooth sampling density. The local field law gives the joint weak limits of all the normalized derivatives by evaluation at zero.

For \(f_n\) the limits of the value and derivative row are standard normal and a centered Gaussian row of covariance \(Q_\mu\), respectively. The latter is nonzero almost surely since \(\operatorname{tr}Q_\mu=1\). Thus Lemma~\ref{lem:tv} applies even for rank one. Every subsequence admits a further subsequence with convergent angular measures, so the scalar conclusion holds on the original sequence.

For \(V_n\) the derivative limit is \(A=D^2G_\mu(0)/(2\pi)^2\). For a real symmetric matrix \(T\), with the Frobenius pairing,
\[
 \Var\langle T,A\rangle=\int(\theta^\tr T\theta)^2\,d\mu(\theta).
\]
The supporting subspace of this Gaussian is therefore the span of the \(\theta\theta^\tr\) for \(\theta\) in the support of \(\mu\), by taking the orthogonal complement of the covariance kernel. It contains \(Q_\mu\). When the directions span the plane, \(Q_\mu\) is positive definite. The determinant is then a nonzero polynomial on the subspace and its zero set has Gaussian measure zero there. This argument also works when the subspace is proper. Lemma~\ref{lem:tv} proves the first case of \eqref{eq:dich}. Both total variation convergence statements extend to every fixed density by smooth approximation in \(L^1\) and contraction under pushforward. This completes Theorem~\ref{thm:values}.

When \(Q_\mu\) has rank one, eventually two nonparallel frequencies \(x,y\) are occupied, since a single antipodal pair would give \(\delta_n=1/\sqrt2\). In fact the gradient law is then absolutely continuous. The coefficient of \(\det(DV_n/k_n)\) at \(x+y\) is
\[
 a_x a_y (x_1y_2-x_2y_1)^2/n^2\ne0.
\]
Indeed the matrix coefficient at \(x\) is \(-a_x xx^\tr/n\), and pair uniqueness leaves just the two orders. A nonzero trigonometric polynomial has a null zero set by one-dimensional slicing. Off that set \(V_n\) is locally a diffeomorphism, so a countable cover by charts gives absolute continuity for every input density. The limiting Gaussian is carried by a line, proving the second case of \eqref{eq:dich} and completing Theorem~\ref{thm:field}.

\begin{example}[A collapse of directions]\label{ex:collapse}
Let \(\pi_0=2+i\), \(w=\bar\pi_0/\pi_0\). For integer \(m\to\infty\) choose \(q\ge1\) with \(|w^q-1|<m^{-2}\) by recurrence of circle rotations. Put \(r=2mq\), \(n=5^r\) and take equal positive amplitudes at
\[
 \pm\pi_0^{r-jq}\bar\pi_0^{jq},\qquad 0\le j<m .
\]
Valuations distinguish the frequencies, so \(\delta_n=(2m)^{-1/2}\). Their directions \(\pm w^{(j-m)q}\) lie within \(1/m\) of \(\pm1\). Values converge in total variation, while the gradient has distance one from its limiting law.
\end{example}

For spanning directions the joint Gaussian value and gradient at zero have a density in \(\R^3\), since the cross covariance vanishes by evenness. Each approximating joint law lies on a smooth image of \(\T^2\) of three-dimensional volume zero. Thus the joint total variation distance is one even in this case.

It is useful to compare the scalar argument with Meckes's gradient fluctuation bound \cite[Theorem 1]{Me}, whose torus application \cite[Theorem 4]{Me} averages over coefficients. Here for uniform \(U\), \(\E|V_n(U)|^2=1\), whereas
\[
 \Var(|V_n(U)|^2)=2\operatorname{tr}(Q_{\mu_n}^2)+O(\delta_n^2)\ge1-O(\delta_n^2).
\]
Indeed in the fourth moment the within-pair contraction gives one and the other two give \(\operatorname{tr}(Q_{\mu_n}^2)\) each, with overlaps bounded as for \eqref{eq:four} by the unit frequency normalization. The higher moments are bounded by \eqref{eq:ZZ} componentwise. Hence the mean absolute fluctuation cannot tend to zero. The regularization above needs only a small probability of a small Jacobian in the limit.

\section{Spatial counts of nodal domains}\label{sec:domains}
The argument combines smooth local convergence with the square localization of Buckley and Wigman \cite[Lemma 3.1 and Section 4]{BW}. See Ingremeau \cite[Section 5.3 and Corollary 7]{I} for a passage from isotropic local limits to counts with nodal length control. Nazarov and Sodin \cite[Theorem 2]{NS} use arbitrary unit mass per zero-set component for tame Gaussian ensembles. Here the points mark open sign domains of one deterministic wave. Although the two signs have equal global counts exactly, the translation interchanging them can move a domain a macroscopic distance. We therefore keep track of signs in the local argument.

\subsection{The local counting functional}
Write \(S_R=(-R/2,R/2)^2\). For \(\sigma\in\{+1,-1\}\) define \(L_R^\sigma(g)\) on continuous functions on \(\overline S_R\) by counting components of the relative open set \(\{\sigma g>0\}\) disjoint from the square boundary. For a function defined on a neighborhood these are precisely the entire sign domains lying in \(S_R\). A path escaping the square must encounter a boundary point of strict sign. Contact of the closure with a zero on the boundary is allowed.

The count is Borel. Fix countable dense samples in the interior and on every edge, including the corners. Each component contains an interior sample, and a component meeting the boundary contains a boundary sample. Connection of two samples in the relative sign set is open in the uniform topology, witnessed by a compact path with positive sign margin. Such paths exist by local path connectedness. Existence of at least \(k\) distinct components missing the boundary is a countable test on these connections.

\begin{lemma}\label{lem:counts}
For solutions of \(-\Delta g=4\pi^2g\) near the closed square,
\begin{equation}\label{eq:area}
 L_R^+(g)+L_R^-(g)\le C R^2
\end{equation}
with an absolute constant. Both counts are locally constant in \(C^2\) at functions with regular zeros, transverse intersections with open edges and nonzero corner values. These three conditions hold almost surely for \(G_\mu\) for every even \(\mu\) on \(S^1\).
\end{lemma}
\begin{proof}
For a contained domain \(D\) of sign \(\sigma\), use \((\sigma g-\epsilon)_+\) on \(D\), extended by zero, as a test. It is compactly supported in \(D\) since the boundary has value zero. The weak equation gives
\[
 \int_{D\cap\{\sigma g>\epsilon\}}|\nabla g|^2
 =4\pi^2\int_D(\sigma g)(\sigma g-\epsilon)_+ .
\]
Letting \(\epsilon\downarrow0\) bounds the first Dirichlet eigenvalue by \(4\pi^2\) via the Rayleigh quotient of these tests, even for irregular boundaries. The planar Faber--Krahn inequality gives a fixed lower bound on area, proving \eqref{eq:area}.

At a regular zero choose a constant direction in which \(g\) is strictly increasing, tangent to the edge for edge zeros. By compactness take finitely many such patches, avoiding corners and all boundary faces except the designated edge of each edge patch. A smooth partition of unity gives a vector field \(W\) tangent to the boundary with \(Dg\,W\) bounded below by a positive constant near the zeros. For \(g'\) sufficiently close in \(C^2\), the entire interpolation \(g_t=(1-t)g+tg'\) has zeros in a smaller such neighborhood and \(Dg_t W\) remains positive there. Choose a smooth cutoff \(\xi\) supported where \(Dg_tW>0\) for every \(t\), equal to one near all these zeros. Use the time-dependent vector field \(-\xi(g'-g)W/(Dg_tW)\), extended by zero. The time-dependent flow preserves the square and its boundary, and transports the zero set because \(g_t\) is constant along the flow near that set. The inverse flow gives equality of the transported zero sets. Signs elsewhere are preserved by continuity. With no zeros, use the positive minimum of \(|g|\).

For nonsingular \(Q_\mu\) the joint Gaussian value and gradient covariance is \(\operatorname{diag}(1,4\pi^2 Q_\mu)\). On the event of \(C^2\) norm at most \(M\), a simultaneous zero of value and gradient forces all three coordinates to be \(O(Mb)\) at a point of a mesh of size \(b\). Bounded joint density gives probability \(O_{\mu,R}(b^{-2}(Mb)^3)\) by a union bound. On an edge use value and tangential derivative, at cost \(O_{\mu,R}(b^{-1}(Mb)^2)\). Let \(b\downarrow0\) and then \(M\to\infty\). Corners have continuous value laws. In rank one the wave is
\(A\cos(2\pi\theta\cdot y)+B\sin(2\pi\theta\cdot y)\)
with independent standard normal \(A,B\). Its zero lines are simple almost surely. Edges parallel to them carry a constant nonzero value almost surely and all other intersections are transverse.
\end{proof}

For a regular transverse field as above, its zero set on the closed square is a compact one-dimensional manifold with boundary, hence a finite union of loops and proper arcs. Each loop bounds a disk inside the square. Its adjacent inner domain is the interior minus the closed disks bounded by its directly nested loops. Proper arcs cannot enter these disks. Outside the outermost disks every component meets the boundary in an open segment. Indeed inserting the disjoint proper arcs one at a time cuts the original square into regions each meeting such a segment, and removing disjoint interior disks leaves those regions connected. Thus the total contained-domain count is exactly the number of complete loops, including in the presence of nesting.

Kurlberg and Wigman \cite[Proposition 1.1 and Theorem 1.3]{KW} give the uniform mean estimate for loops and the weak continuity of \(\cns\) for even probability spectra supported on the closed unit disk, including measures with atoms. Their square is \([-T,T]^2\), so take \(T=R/2\). A loop touching the boundary without crossing it is excluded almost surely by transversality. Symmetry under \(G_\mu\mapsto-G_\mu\) therefore gives
\begin{equation}\label{eq:mean}
 \E L_R^\sigma(G_\mu)=\tfrac12\cns(\mu)R^2+O(R),\qquad R\ge1.
\end{equation}
This uses only expectations, with no ergodicity assumption.

Here is a direct check of the normalization and uniformity in this monochromatic case, following the tiling argument of \cite{KW}. A segment of length \(t\) has at most \(2t\) zeros in expectation. Indeed its zeros are almost surely simple with nonzero endpoints by the edge argument in Lemma~\ref{lem:counts}. Count sign changes on equally spaced subdivisions of mesh \(b\to0\), almost surely missing the zeros at all subdivision points. For \(b\le1/2\), the correlation of successive values is at least \(\cos(2\pi b)\) by \eqref{eq:cov}. Two standard Gaussians of correlation \(r\) have opposite signs with probability \(\arccos(r)/\pi\), by projecting a rotationally symmetric Gaussian onto two unit directions of that angle. Each step therefore costs at most \(2b\) in expectation. The sign changes tend almost surely to the zero count, so Fatou's lemma gives the bound.

Write \(a_R=R^{-2}\E(L_R^++L_R^-)(G_\mu)\). Tile a square of side \(mR\) with \(m^2\) squares of side \(R\). Any contained domain missed by the tiles meets an internal dividing segment at a point of strict sign. Each nonzero interval on that segment lies in one domain. Stationarity and the segment estimate give
\[
 0\le a_{mR}-a_R\le \frac{2(m-1)(2mR+1)}{m^2R^2}\le\frac6R,\qquad R\ge1.
\]
For \(mR\le t<(m+1)R\), monotonicity bounds \(t^2a_t\) between the corresponding unnormalized expectations. At fixed \(R\) this traps the lower and upper limits of \(a_t\) in \([a_R,a_R+6/R]\). Taking \(R\to\infty\) gives a limit with uniform error. At fixed \(R\), weak convergence of the angular measures gives convergence of Gaussian finite-dimensional laws by \eqref{eq:cov} and tightness in \(C^2\) by the same Sobolev bounds as in Section~\ref{sec:weak}. Lemma~\ref{lem:counts} gives continuity of \(a_R\) and hence of its uniform limit.

For each fixed \(R\), along \(\mu_n\Rightarrow\mu\), Theorem~\ref{thm:field} and Lemma~\ref{lem:counts} now imply
\begin{equation}\label{eq:localcount}
 \int h(u)L_R^\sigma(g_{n,u})\,du\longrightarrow
 \left(\int h\,du\right)\E L_R^\sigma(G_\mu).
\end{equation}
Indeed truncate the count at the deterministic bound \eqref{eq:area} on the ambient function space and use almost sure continuity at the limit. Apply this to each nonzero positive or negative part of \(h\), normalized to be a probability density.

\subsection{From squares to marks}
Let \(\ell_j(D)\) be the length of the projection of a torus domain \(D\) to the \(j\)-th coordinate circle. Then
\begin{equation}\label{eq:project}
 \sum_D\ell_j(D)\le2\sqrt n.
\end{equation}
On each fiber the restriction of \(f_n\) is a trigonometric polynomial of degree at most \(\lfloor\sqrt n\rfloor\). An identically zero fiber meets no domain. Otherwise it has at most \(2\lfloor\sqrt n\rfloor\) zeros and at most that many nonzero intervals, counting a nonvanishing full circle as one. Each interval belongs to one domain. Integrate over fibers, using countability of the open domains.

Fix \(R>1\) and \(s=R/\sqrt n<1\). Let \(M_s^\sigma(u)\) count marks of sign \(\sigma\) in the open square of side \(s\) centered at \(u\). The square embeds in the torus. Its contained domains of sign \(\sigma\) correspond by lifting to those counted by \(L_R^\sigma(g_{n,u})\). Each such domain contributes a mark. If \(M_s,L_R\) count both signs together, then pointwise
\[
 0\le M_s^\sigma-L_R^\sigma\le M_s-L_R .
\]
Consequently the integrated error \(O(R)\) already follows from \cite[Lemma 3.1]{BW} after multiplication by \(s^2\). We give the short calculation for an explicit constant. The area of centers capturing a given mark is \(s^2\), whereas the area capturing its whole domain is
\begin{equation}\label{eq:centers}
 (s-\ell_1(D))_+(s-\ell_2(D))_+ .
\end{equation}
This is the projection formula of \cite[Section 4]{BW}. Each projection is connected, hence an arc or the entire circle, and each coordinate of the center has the indicated available length. Endpoint choices have no effect on area. Figure~\ref{fig:centers} depicts the loss. It is at most \(s(\ell_1(D)+\ell_2(D))\). Summing the nonnegative discrepancies by Tonelli and using \eqref{eq:project} gives
\begin{equation}\label{eq:error}
 0\le\int\big(M_s^\sigma(u)-L_R^\sigma(g_{n,u})\big)\,du\le4R.
\end{equation}
This works for wrapping domains as well. Taking one fixed \(R\) and using \eqref{eq:area} proves that the total number of domains is \(O(n)\) for large \(n\).

\clearpage
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.03cm,y=1.03cm,font=\small,
 dim/.style={deep,line width=.45pt,{Stealth[length=4pt]}-{Stealth[length=4pt]}},
 guide/.style={deep!55,densely dashed,thin}]
 \begin{scope}[shift={(0,-.1)}]
 \node[deep] at (1.4,3.33) {\textbf{Domain projections}};
 \draw[guide] (0,0) rectangle (2.8,1.9);
 \draw[fill=pale,draw=sea,line width=1pt]
 (0,.62) .. controls (0,1.32) and (.43,1.9) .. (1.04,1.9)
 .. controls (1.48,1.9) and (1.52,1.18) .. (2.06,1.32)
 .. controls (2.49,1.44) and (2.8,1.4) .. (2.8,.95)
 .. controls (2.8,.48) and (2.21,.47) .. (1.83,.32)
 .. controls (1.42,.15) and (1.22,0) .. (.82,0)
 .. controls (.30,0) and (0,.15) .. cycle;
 \fill[amber] (1,.7) circle (2.15pt) node[right=2pt,amber] {\(p_D\)};
 \node[deep] at (.8,1.37) {\(D\)};
 \draw[dim] (0,-.28)--node[below] {\(\ell_1\)} (2.8,-.28);
 \draw[dim] (-.28,0)--node[left] {\(\ell_2\)} (-.28,1.9);
 \end{scope}
 \begin{scope}[shift={(7,.1)}]
 \node[deep] at (1,3.13) {\textbf{Admissible centers}};
 \draw[fill=sand,draw=amber,line width=.8pt] (-1.1,-1.4) rectangle (3.1,2.8);
 \draw[fill=pale,draw=sea,line width=1pt] (.7,-.2) rectangle (2.1,2.1);
 \node[align=center,amber] at (-.21,.95) {mark\\only};
 \node[align=center,deep,font=\footnotesize] at (1.4,.95) {whole\\domain};
 \draw[dim] (.7,-.48)--node[below] {\(s-\ell_1\)} (2.1,-.48);
 \draw[dim] (2.35,-.2)--node[rotate=90,below] {\(s-\ell_2\)} (2.35,2.1);
 \draw[dim] (-1.1,-1.65)--node[below] {\(s\)} (3.1,-1.65);
 \end{scope}
\end{tikzpicture}
\caption{The projection formula \eqref{eq:centers} in a local chart. Left, a schematic domain and its mark. Right, centers of squares of side \(s\) that contain the mark fill the outer square. Those containing the entire domain fill the inner rectangle. Only the surrounding band contributes to the discrepancy in \eqref{eq:error}.}
\label{fig:centers}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:nodal}]
Averaging \(h\) on the square centered at each mark costs at most its modulus of continuity \(\omega_h(s)\) per mark. Using \(s^2/R^2=1/n\) and \eqref{eq:error} gives
\[
 \left|\frac1n\sum_{D\ \text{of sign }\sigma} h(p_D)
 -\frac1{R^2}\int h(u)L_R^\sigma(g_{n,u})\,du\right|
 \le C\omega_h(s)+\frac{4\norm h_\infty}{R}.
\]
Along \(\mu_n\Rightarrow\mu\), take \(n\to\infty\) at fixed \(R\) by \eqref{eq:localcount}, then \(R\to\infty\) by \eqref{eq:mean}. The bound is uniform in all marks. Weak continuity permits replacing \(\cns(\mu)\) by \(\cns(\mu_n)\). Compactness of the angular measures gives the result on the original sequence, and addition gives \eqref{eq:marks}.

On each angular subsequence with a weak limit, the resulting weak convergence of finite marked measures applies to indicators of sets with area-zero boundary. Choosing marks in \(B\) whenever possible counts domains meeting \(B\). Choosing marks outside \(B\) whenever possible counts those contained in \(B\). The same compactness argument finishes the proof.
\end{proof}

\section*{Contributions}
Mark Gladden directed the research and takes responsibility for the manuscript. AI tools contributed to the mathematical derivations, criticism of the arguments, literature review and preparation of the text and figures. The arguments are written proofs subject to the stated arithmetic inputs. No human or formal verification of these proofs is claimed.

\clearpage
\small
\setlength{\bibsep}{5pt}
\raggedright
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}